\documentclass[11pt]{amsart}

\usepackage{amsmath,yhmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathrsfs} 
\usepackage[mathscr]{eucal} 
\usepackage{bbm} 
\usepackage{mathtools}
\usepackage[all]{xy}
\usepackage{tikz}
\usepackage{tikz-cd}
\usepackage[inline]{enumitem}
\allowdisplaybreaks
\usepackage{stmaryrd} 
\usepackage{epigraph}

\numberwithin{equation}{section}
\usepackage{caption}
\usepackage{geometry}
\usepackage{parskip}
\usepackage{setspace}
\usepackage{tikz}
\tikzset{Equal/.style={-,double line with arrow={-,-}}} 
\usetikzlibrary{decorations.markings,arrows.meta}

\usepackage[colorlinks, linkcolor=black,citecolor=blue, urlcolor=cyan, unicode, bookmarksnumbered]{hyperref}

\usepackage{aliascnt}

\theoremstyle{plain}

\newtheorem{Thm}{Theorem}[section]

\newtheorem*{Thm*}{Theorem}

\newaliascnt{prop}{Thm}
\newtheorem{Prop}[prop]{Proposition}
\aliascntresetthe{prop}

\newaliascnt{lemma}{Thm}
\newtheorem{Lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{coro}{Thm}

\aliascntresetthe{coro}

\newtheorem{Lemma*}{Lemma}
\newtheorem*{Prop*}{Proposition}
\newtheorem*{Coro*}{Corollary}

\theoremstyle{definition}

\newaliascnt{def}{Thm}
\newtheorem{Def}[def]{Definition}
\aliascntresetthe{def}

\newtheorem*{Def*}{Definition}

\newaliascnt{Eg}{Thm}

\aliascntresetthe{Eg}

\newtheorem*{eg*}{Example}

\theoremstyle{remark}

\newaliascnt{rmk}{Thm}

\aliascntresetthe{rmk}

\newtheorem*{RMK*}{Remark}

\newcommand{\bC} { {\mathbb{C}}}
\newcommand{\bR} { {\mathbb{R}}}

\newcommand{\supp}{{\operatorname{supp}}}

\newcommand{\DHam}{{\mathfrak{DHam}}}
\newcommand{\gsupp}{\gamma\text{-}\supp}
\newcommand{\cVit}{c_{\mathrm{Vit}}}
\newcommand{\numberthis}{\stepcounter{equation}\tag{\theequation}}

\title[Non-squeezing for the Humilière completion]
{Non-squeezing for the Humilière completion of the Hamiltonian group}
\author{}
\address{Bingyu Zhang,\newline Department of Mathematics, Kyiv School of Economics, 3 Mykoly Shpaka St, Kyiv, 02000, Ukraine.}
\email{bzhang@kse.org.ua}
\curraddr{School of Mathematics, Institute for Advanced Study, 1 Einstein Dr, Princeton, NJ 08540, USA.}
\email{byzhang@ias.edu}
\date{\today}

\begin{document}

\begin{abstract}In this note, we explain that a non-squeezing property in $C^0$-symplectic geometry. Specifically, we show that the coisotropic correspondence of the $\gamma$-support of an element in the  Humilière completion of compactly supported Hamiltonian group has the non-squeezing property.
\end{abstract}

\maketitle

\section{Introduction}

Let $M=\bC^n=\bR^{2n}$ with its standard symplectic form $\omega$.
For $r>0$, let $B^{2n}(r)$ denote the open ball of radius $r$,
and set $ Z^{2n}(r) =B^2(r)\times \bC^{n-1}.$ Gromov's non-squeezing theorem states that if there exists a symplectic embedding
$B^{2n}(R)\hookrightarrow Z^{2n}(r)$, then we have $R\leq  r$
\cite{gromov1985}, which is the first symplectic rigidity result we know. One may ask what rigidity phenomena are preserved in $C^0$-symplectic geometry, which is known not always to be the case (for example, the Arnold conjecture for Hamiltonian homeomorphisms is not true \cite{C0arnold}).

In this note, we consider a different aspect, the non-squeezing property for the Humilière completion $\widehat{\DHam}(M)$
\cite{humiliere2008completions}, the completion of the group $\DHam_c(M)$ of compactly supported Hamiltonian
diffeomorphisms with respect to the $\gamma$-distance.

By definition, an element $\varphi\in\widehat{\DHam}(M)$ is an equivalence class of Cauchy sequences of compactly supported Hamiltonian
diffeomorphisms with respect to the $\gamma$-distance, which is not necessarily a map. One can associate an element $\Gamma_\varphi$ in the Humilière completion of Lagrangians in $\overline{M}\times M$ as the $\gamma$-limit of graphs; and we can consider its $\gamma$-support, introduced in \cite{viterbo2026supports}, as a correspondence, 
\[ \gsupp(\Gamma_\varphi)\subset \overline{M}\times M.\]
It is shown in \cite[Theorem 7.12]{viterbo2026supports}\footnote{Notice that the cited theorem is stated for the Humilière completion of compact Lagrangian submanifolds, however its argument works for $\gsupp(\Gamma_\varphi)$. The same situation applies to all the statements about $\Gamma_\varphi$ and $ \gsupp(\Gamma_\varphi)$.} that $\gsupp(\Gamma_\varphi)$ is co-isotropic in a particular non-smooth sense. We recall them in Section~\ref{Sec: spectral distance}. Notice there that this definition is slightly different with \cite[Remark 6.6]{viterbo2026supports}, where the diagonal is removed; we do not remove the diagonal here.

Therefore, for an open set $U\subset M$, denote the image of the correspondence $\gsupp(\Gamma_\varphi)$ by
\[
  \varphi_\gamma(U)
  \coloneqq \{y\in M\mid (x,y)\in\gsupp(\Gamma_\varphi)
                   \text{ for some }x\in U\}.
\]
If $\varphi$ is smooth, we have $\gsupp(\Gamma_\varphi)=\Gamma_\varphi$ \cite[Proposition 6.24.]{viterbo2026supports}.
Thus $\varphi_\gamma(U)=\varphi(U)$ in the smooth case.

The main result of this note is the following non-squeezing theorem.
\begin{Thm}\label{Coro: ball}
Let $r>0$ and let $\varphi\in\widehat{\DHam}(M )$.
If $\varphi_\gamma(B^{2n}(1))\subset\overline{Z^{2n}(r)}$, then $1\leq  r$.
\end{Thm}
It follows directly from a more general result as explained in the following. We write $\cVit$ for Viterbo's spectral capacity \cite{viterbo1992symplectic}. It is known that $\cVit(B^{2n}(r))=\cVit(Z^{2n}(r))=\pi r^2$. 
\begin{Prop}\label{Thm: cylinder}
Let $U\subset M$ be open and let $\varphi\in\widehat{\DHam}(M )$.
For every $r>0$, we have
\[
  \varphi_\gamma(U)\subset\overline{Z^{2n}(r)}
  \quad\Longrightarrow\quad
  \cVit(U)\leq \pi r^2.
\]
\end{Prop}

\subsection*{Correspondence} Bingyu ZHANG, the contributor, is responsible for the necessary correspondence and explanation about this note.

\subsection*{Acknowledgment} The contributor gives thanks for the helpful discussion with Claude Viterbo and Vincent Humilière.

\section{\texorpdfstring{$\gamma$-distance and $\gamma$-support}{}}
\label{Sec: spectral distance}

\subsection{The spectral invariant and Viterbo's capacity}For a smooth Hamiltonian $H$ with compact spatial
support on $[0,1]\times M$, we denote its flow by $\varphi_H^t$ and its
time-one map by $\varphi_H$. Write $c_+(\psi)$ and $c_-(\psi)$ for
Viterbo's spectral invariants of $\psi\in\DHam_c(M)$. And we denote the $\gamma$-norm/distance by
\[
  \gamma(\psi)=c_+(\psi)-c_-(\psi),\qquad d_\gamma(\psi,\rho)=\gamma(\psi^{-1}\rho).
\]
See \cite[Section 4]{viterbo1992symplectic} for their definitions and their properties. Precisely, we need the following: The $\gamma$-distance
$d_\gamma$ is bi-invariant. The invariants satisfy $c_-\leq 0\leq  c_+$ and are monotone in the generating Hamiltonian. In particular, $H\geq 0$ gives
$c_-(\varphi_H)=0$ and hence $\gamma(\varphi_H)=c_+(\varphi_H)$.

For an open set $U\subset M$, Viterbo's capacity is defined by
\[
 \cVit(U)=
 \sup\{c_+(\varphi_K)\mid K\in C_c^\infty([0,1]\times M),\
                          \supp(K)\subset[0,1]\times U\}.
\]
As computed in \cite{viterbo1992symplectic}, we have
\[
 \cVit(B^{2n}(r))=\cVit(Z^{2n}(r))=\pi r^2.
\]

\begin{Lemma}\label{Lem: autonomous tests}
For every open $U\subset M$,
\[
 \cVit(U)=\sup\{\gamma(\varphi_H)\mid H\in C_c^\infty(M), \,\supp(H)\subset U,\,\ H\geq 0\}.
\]
\end{Lemma}

\begin{proof}
The right-hand side is at most $\cVit(U)$ since
$\gamma(\varphi_H)=c_+(\varphi_H)$ for $H\geq 0$.
Conversely, let $K$ be a Hamiltonian in the definition of $\cVit(U)$.
Choose $0\leq \beta\leq 1$ in $C_c^\infty(U)$ equal to $1$ on $\cup_{t\in [0,1]}\supp(K_t)$. Put $H=\max(0,\max K)\beta$.
Then $K(t,x)\leq  H(x)$ for all $(t,x)$.
Monotonicity gives $c_+(\varphi_K)\leq  c_+(\varphi_H)=\gamma(\varphi_H)$.
\end{proof}

\subsection{The graph in the completion}
Let $\Delta=\Delta_M$ as the diagonal Lagrangian of $\overline{M}\times M$, and let $\mathcal L(\Delta)$ be its orbit under
$\DHam_c(\overline{M}\times M)$. We abuse notation for the Lagrangian spectral distance $d_\gamma$
on this orbit \cite{viterbo1992symplectic}. 

For $\psi,\rho\in\DHam_c(M )$, we denote by $\Gamma_\psi, \Gamma_\rho
$ their graphs. We have
\[
  d_\gamma(\Gamma_\psi,\Gamma_\rho)
   =d_\gamma(\Delta,\Gamma_{\psi^{-1}\rho})
   =\gamma(\psi^{-1}\rho).
   \numberthis\label{Eq: graph isometry}
\]

Denote the metric completion of $\mathcal L(\Delta)$ by
$\widehat{\mathcal L}(\Delta)$. For $\varphi\in\widehat{\DHam}(M )$
choose $\varphi_j\in\DHam_c(M )$ with $d_\gamma(\varphi_j,\varphi)\to0$.
By \autoref{Eq: graph isometry}, the limit
\[
 \Gamma_\varphi=\lim_{j\to\infty}\Gamma_{\varphi_j}
               \quad\text{in }\widehat{\mathcal L}(\Delta)
\]
exists and is independent of the choice of $\varphi_j$. The isometric
action of $\DHam_c(\overline{M}\times M)$ on $\mathcal L(\Delta)$ extends to their completions. For $\Psi\in\DHam_c(\overline{M}\times M)$ and
$L\in\widehat{\mathcal L}(\Delta)$, we have
\[
 d_\gamma(L,\Psi(L))\leq \gamma(\Psi).
 \numberthis\label{Eq: Lagrangian estimate}
\]
For a smooth $L$, this is the inequality $\widetilde\gamma\leq \gamma$
of \cite[Definition~2.10 and Proposition~2.13]{humiliere2008completions}, applied in
$\overline{M}\times M\simeq T^*\Delta$. The estimate extends to the completion
by continuity of $\gamma$-norm/distance.

\subsection{\texorpdfstring{ $\gamma$-support}{}}
We first recall the definition for exact Lagrangian case. Let $L\in{\mathcal L}(M)$ be the set of compact Lagrangian in $M$ and $L\in\widehat{\mathcal L}(M)$ as its Humilière completion. 

\begin{Def}[{\cite[Definition~6.1]{viterbo2026supports}}]\label{Defi: support}
For $L\in\widehat{\mathcal L}(M)$ the $\gamma$-support $\gsupp(L)$
is the set of points $p\in  M$ such that every open neighborhood
$V$ of $p$ admits $\Psi\in\DHam_c(V)$ with $d_\gamma(L,\Psi(L))>0$.
\end{Def}

In particular, $\gsupp(L)$ is closed. For $L\in\mathcal L(M)$ smooth Lagrangian, one
has $\gsupp(L)=L$ \cite[Proposition~6.24(1)]{viterbo2026supports}. We will use the
following consequence of \autoref{Defi: support}.

\begin{Lemma}[{\cite[Lemma~6.10(1)]{viterbo2026supports}}]\label{Lem: support}
Let  $L\in\widehat{\mathcal{L}}(M)$ and $K$ be a compactly supported Hamiltonian on $M$.
If $\supp(\varphi_K)\cap \gsupp(L)=\varnothing$, then
$\varphi_K(L)=L$.
\end{Lemma}

Then we remark that it is direct to adopt the definition and Lemma to the $\widehat{\mathcal L}(\Delta)$ case, even though $\Delta$ is non-compact, since we only consider compactly supported Hamiltonian group $\DHam_c$ (in particular, Hamiltonian functions here are compactly supported). In the following, we will use the setting without further indication.

\section{Proof of \autoref{Thm: cylinder}}
\label{Sec: proof}

Here, our condition is $\varphi_\gamma(U)\subset\overline{Z^{2n}(r)}$ for $\varphi\in\widehat{\DHam}(M )$. Our goal is to show $\cVit(U)\leq\pi r^2$.

By \autoref{Lem: autonomous tests}, we have
\[
  \cVit(U)=\sup\bigl\{\gamma(\varphi_H)\mid
    H\in C_c^\infty(M),\ H\geq 0,\ \supp(H)\subset U\bigr\}.
\]
Therefore, it suffices to show that
$\gamma(\varphi_H)\leq\pi r^2$ for every such $H$. Fix such an $H$. We shall prove $\gamma(\varphi_H)\leq\pi s^2$
for every fixed $s>r$. If so, we take $s\to r$ to conclude.

We choose a sequence $\varphi_j\in\DHam_c(M)$ that is $\gamma$-convergent to $\varphi$. Write $(x,y)\in \overline{M}\times M$ and $y=(y_1,\ldots,y_n)\in\bC^n$.

We take a smooth function $\chi(z):M\to [0,1]$ such that $\chi$ only depends on $|z_1|^2$, $\chi=1$ on a neighborhood of $\overline{Z^{2n}(r)}$ and
$\supp(\chi)\subset Z^{2n}(s)$. For each $j$, we take a compactly supported smooth function $\eta_j(z):M\to [0,1]$ such that $\eta_j$ only depends on $|z|^2$ and $\eta_j=1$ on a neighborhood of $\varphi_j(\supp(H))$.

Define two autonomous Hamiltonians on $\overline{M}\times M$ by
\[
 F_j(x,y)=H(x)\eta_j(y),\qquad
 G_j(x,y)=H(x)\eta_j(y)\chi(y).
\]
Both Hamiltonians have compact support. But the support of $\eta_j$ may depend
on $j$.

We first compute the action of $\varphi_{F_j}$ on $\Gamma_{\varphi_j}$. 

For
$x\in\supp(H)$, we have
\[
  \varphi_{F_j}(x,\varphi_j(x))= \big((\varphi_H)^{-1}(x),\,\varphi_j(x)\big).
\]
This could be done by solving the Hamiltonian equation directly. Consequently, we have
\[
 \varphi_{F_j}(\Gamma_{\varphi_j})=\Gamma_{\varphi_j\circ\varphi_H}.
\]
Therefore, \autoref{Eq: graph isometry} gives
\[
 d_\gamma\big(\Gamma_{\varphi_j},\varphi_{F_j}(\Gamma_{\varphi_j})\big)
    =\gamma\big(\varphi_j^{-1}\circ\varphi_j\circ\varphi_H\big)
    =\gamma(\varphi_H).
 \numberthis\label{Eq: on smooth graph}
\]

We next compare $F_j$ and $G_j$ on $\Gamma_\varphi$. Their difference $(F_j-G_j)(x,y)=H(x)\eta_j(y)(1-\chi(y))$ is supported in $\supp(H)\times\supp(1-\chi)$. If
$(x,y)\in\gsupp(\Gamma_\varphi)$ and $x\in\supp(H)\subset U$, the hypothesis $\varphi_\gamma(U)\subset\overline{Z^{2n}(r)}$ gives
$y\in\overline{Z^{2n}(r)}$. 

However, the function $1-\chi$ vanishes near every
such $y$. Hence
\[
  \supp(F_j-G_j)\cap\gsupp(\Gamma_\varphi)=\varnothing,
\]
and then 
\autoref{Lem: support} gives 
\[\varphi_{F_j-G_j}(\Gamma_\varphi)
=\Gamma_\varphi.\] 

Moreover, the functions $|y|^2$ and $|y_1|^2$ Poisson
commute, so it follows that
\[
  \{\eta_j,\chi\}=0,\qquad
  \{F_j,\chi \circ \operatorname{pr}_y\}=0,\qquad
  \{G_j,F_j-G_j\}=0.
\]
The flows of $G_j$ and $F_j-G_j$ therefore commute, and
$\varphi_{F_j}=\varphi_{G_j}\circ\varphi_{F_j-G_j}$. In particular,
\[
  \varphi_{F_j}(\Gamma_\varphi)=\varphi_{G_j}(\Gamma_\varphi).
  \numberthis\label{Eq: on generalized graph}
\]

By \autoref{Eq: on smooth graph}, the triangle inequality and the
isometric action of $\varphi_{F_j}$ give
\[
\begin{aligned}
\gamma(\varphi_H)
&= d_\gamma\bigl(\Gamma_{\varphi_j},
                 \varphi_{F_j}(\Gamma_{\varphi_j})\bigr) \\
&\leq d_\gamma(\Gamma_{\varphi_j},\Gamma_\varphi)
    + d_\gamma\bigl(\Gamma_\varphi,\varphi_{F_j}(\Gamma_\varphi)\bigr) 
    + d_\gamma\bigl(\varphi_{F_j}(\Gamma_\varphi),
                    \varphi_{F_j}(\Gamma_{\varphi_j})\bigr) \\
&= d_\gamma(\Gamma_{\varphi_j},\Gamma_\varphi)
    + d_\gamma\bigl(\Gamma_\varphi,\varphi_{F_j}(\Gamma_\varphi)\bigr)
    + d_\gamma(\Gamma_\varphi,\Gamma_{\varphi_j}) \\
&= 2d_\gamma(\Gamma_{\varphi_j},\Gamma_\varphi)
    + d_\gamma\bigl(\Gamma_\varphi,\varphi_{F_j}(\Gamma_\varphi)\bigr).
\end{aligned}
\]
By \autoref{Eq: on generalized graph} and \autoref{Eq: Lagrangian estimate}, we have
\[
d_\gamma\bigl(\Gamma_\varphi,\varphi_{F_j}(\Gamma_\varphi)\bigr)
= d_\gamma\bigl(\Gamma_\varphi,\varphi_{G_j}(\Gamma_\varphi)\bigr) 
\leq \gamma(\varphi_{G_j}).
\]

However, since $G_j\geq 0$ and
$\supp(G_j)\subset \overline{M}\times Z^{2n}(s)$, the definition of capacity gives
\[
 \gamma(\varphi_{G_j})
    =c_+(\varphi_{G_j})
    \leq \cVit\big(\overline{M}\times Z^{2n}(s)\big)
    = \cVit\big(Z^{4n}(s)\big) = \pi s^2.
\]
Therefore, we have
\[\gamma(\varphi_H) \leq 2d_\gamma(\Gamma_{\varphi_j},\Gamma_\varphi) + \gamma(\varphi_{G_j}) \leq 2d_\gamma(\Gamma_{\varphi_j},\Gamma_\varphi) + \pi s^2.\]

The left-hand side is independent of $j$. Then we conclude that $\gamma(\varphi_H) \leq \pi s^2$ by taking $j\to \infty$.

\bibliographystyle{bingyu}
\bibliography{bibtex}

\end{document}